\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathcal{C}}
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\DeclareMathOperator{\id}{id}

\title{Retract-free presentations of presentable objects}
\subjclass[2020]{Primary 18C35; Secondary 18A30}
\date{}

\begin{document}

\begin{abstract}
Let $\kappa \le \lambda$ be regular cardinals.
It is easy to see that every $\lambda$-presentable object in a locally $\kappa$-presentable category is a retract of the colimit of a $\lambda$-small diagram of $\kappa$-presentable objects.
Ad\'amek and Rosick\'y state that the retract is unnecessary, but it has been unclear how the proof they cite yields this.
We give a short proof, which adapts an argument of Makkai and Par\'e, and a variant that has been formalised in Lean.
\end{abstract}

\maketitle

\section{Introduction}

Let $\kappa$ be a regular cardinal.
A set is \emph{$\kappa$-small} if its cardinality is less than $\kappa$, and a category is \emph{$\kappa$-small} if its set of morphisms is $\kappa$-small.
The purpose of this note is to prove the following.

\begin{theorem}\label{thm:main}
Let $\kappa \le \lambda$ be regular cardinals, let $\C$ be a locally $\kappa$-presentable category, and let $X$ be an object in $\C$.
The following are equivalent:
\begin{enumerate}
\item $X$ is $\lambda$-presentable.
\item $X$ is the colimit of a diagram of $\kappa$-presentable objects in $\C$ indexed by a $\lambda$-small category.
\end{enumerate}
\end{theorem}

The implication (ii) $\Rightarrow$ (i) is standard.
It is also well known, and easy to verify, that every $\lambda$-presentable object is a \emph{retract} of a colimit as in (ii).
The point is that the retract is unnecessary: in other words, every $\lambda$-presentable object has a \emph{retract-free presentation} by $\kappa$-presentable objects.
We make no claim that the indexing category can be chosen to be $\kappa$-filtered.

The theorem is stated by Ad\'amek and Rosick\'y \cite[Remark~1.30]{adamekRosicky1994}.
They prove the version with retracts, and for the rest they refer to pp.~35--37 of the book of Makkai and Par\'e \cite{makkaiPare1989}.
Those pages contain \cite[Lemma~2.5.2]{makkaiPare1989}, which rewrites an iterated colimit as the colimit of a single diagram.
Its statement does not bound the size of that diagram, and as Barton observes \cite{bartonQuestion}, the indexing category constructed in the proof has no obvious bound on its size.
Shulman reported in a comment on MathOverflow having been unable to extract the removal of the retract from the cited pages \cite{shulmanComment}, and Barton asked for a proof \cite{bartonQuestion}.
Barton also answered the question \cite{bartonAnswer}, by means of the fat small object argument of Makkai, Rosick\'y and Vok\v{r}\'inek \cite{mrv2014}.
Thus the theorem is not new.

There is an analogous result for accessible categories, namely \cite[Proposition~2.3.11]{makkaiPare1989}.
If $\kappa$ is sharply smaller than $\lambda$, then the $\lambda$-presentable objects in a $\kappa$-accessible category are the colimits of $\lambda$-small $\kappa$-filtered diagrams of $\kappa$-presentable objects.
Rosick\'y wrote that this should have been the reference in \cite[Remark~1.30]{adamekRosicky1994}, but withdrew this after Shulman asked whether the proof relies on filteredness \cite{rosickyAnswer}.
Nevertheless, the main idea can be adapted.
In Claim~1 of that proof, a diagram is enlarged by morphisms that represent an idempotent on its colimit, and filteredness is used to find a vertex to serve as the codomain of each such morphism.
In a locally $\kappa$-presentable category, we can instead adjoin the colimit of a $\kappa$-small part of the diagram for each vertex.
Whether this step has appeared before is unknown.

The question of whether such retracts are necessary is older.
Gabriel and Ulmer \cite[Satz~7.6]{gabrielUlmer1971} characterise the presentable objects as retracts of certain coequalisers of coproducts of members of a regular generating set, and discuss when the retract can be omitted.
In \cite[7.7(e)]{gabrielUlmer1971}, they remark that, under a condition on the category, they know of no example in which it is needed.
Theorem~\ref{thm:main} concerns the generating set of all $\kappa$-presentable objects (up to isomorphism), and does not settle the question for an arbitrary generating set.

Section~\ref{sec:short} contains a short proof of the theorem.
Section~\ref{sec:multispans} contains the variant that has been formalised, in which diagrams are replaced by multispans.
Section~\ref{sec:formalisation} describes the formalisation and how this note was produced.

\section{The short proof}\label{sec:short}

In this section, diagrams are indexed by graphs, and a graph is \emph{$\lambda$-small} if its set of vertices and its set of edges are both $\lambda$-small.
If $\lambda$ is an uncountable regular cardinal, then a $\lambda$-small graph generates a $\lambda$-small free category, and a diagram on the graph has the same colimit as its extension to the free category.

\begin{proof}[Proof of Theorem~\ref{thm:main}, \textup{(i)} $\Rightarrow$ \textup{(ii)}]
If $\lambda = \kappa$, then there is nothing to prove, so we may assume that $\lambda > \kappa$.
In particular, $\lambda$ is uncountable.

Let $X$ be a $\lambda$-presentable object in $\C$.
Then $X$ is a retract of the colimit $B$ of a diagram $D : I \to \C$ of $\kappa$-presentable objects, where $I$ is a $\lambda$-small graph.
Let $e : B \to B$ be the corresponding idempotent, so that $X$ is the coequaliser of $e$ and $\id_B$, and let $b_i : D i \to B$ be the coprojections.

For each $\kappa$-small subgraph $S \subseteq I$, let $B_S$ be the colimit of the restriction of $D$ to $S$.
It is a $\kappa$-presentable object, and $B$ is the $\kappa$-directed colimit of the objects $B_S$.
Hence, for each vertex $i$ of $I$, there exist a $\kappa$-small subgraph $S(i) \subseteq I$ and a morphism $e_i : D i \to B_{S(i)}$ such that the composite of $e_i$ and the canonical morphism $B_{S(i)} \to B$ is $e \circ b_i$.
Enlarge the diagram $D$ by adjoining the following for each vertex $i$ of $I$:
\begin{itemize}
\item the object $B_{S(i)}$,
\item the coprojection $D j \to B_{S(i)}$ for each vertex $j$ of $S(i)$, and
\item the morphism $e_i : D i \to B_{S(i)}$.
\end{itemize}
Since $\lambda$ is regular, the enlarged diagram is $\lambda$-small, and its objects are $\kappa$-presentable.

A cocone on the enlarged diagram with vertex $Y$ restricts to a cocone on $D$, which corresponds to a morphism $x : B \to Y$.
Compatibility with the coprojections says that the component at $B_{S(i)}$ is the composite of the canonical morphism $B_{S(i)} \to B$ and $x : B \to Y$.
Compatibility with $e_i$ then says that $x \circ e \circ b_i = x \circ b_i$.
Thus, cocones on the enlarged diagram with vertex $Y$ correspond to morphisms $x : B \to Y$ such that $x \circ e = x$, and so the colimit is $X$.
\end{proof}

\section{The proof with multispans}\label{sec:multispans}

The formalised proof uses the same enlargement, but presents diagrams differently.
There are no composites to keep track of, so $\lambda$ need not be uncountable and there is no need to treat the case $\lambda = \kappa$ separately.
Throughout this section, $\C$ is a cocomplete category.

\begin{definition}
A \textbf{multispan} $M$ in $\C$ consists of the following data:
\begin{itemize}
\item a set $L$ and a set $R$, with maps $s, t : L \to R$;
\item an object $M l$ in $\C$ for each $l \in L$ and an object $M r$ in $\C$ for each $r \in R$; and
\item morphisms $u_l : M l \to M s(l)$ and $v_l : M l \to M t(l)$ in $\C$ for each $l \in L$.
\end{itemize}
A \textbf{multicofork} on $M$ is an object $Y$ in $\C$ equipped with a morphism $y_r : M r \to Y$ for each $r \in R$, such that $y_{s(l)} \circ u_l = y_{t(l)} \circ v_l$ for every $l \in L$.
A \textbf{multicoequaliser} of $M$ is a universal multicofork on $M$.
\end{definition}

We refer to the elements of $L$ and $R$ as \emph{left} and \emph{right} indices, respectively.
A multicoequaliser of $M$ is the same thing as a colimit of a diagram indexed by a category whose set of objects is $L + R$, with two non-identity morphisms for each element of $L$.
For an infinite cardinal $\lambda$, this category is $\lambda$-small if $L$ and $R$ are $\lambda$-small, in which case we say that $M$ is \emph{$\lambda$-small}.
In particular, if $\lambda$ is regular and $M$ is a $\lambda$-small multispan of $\lambda$-presentable objects, then its multicoequaliser is $\lambda$-presentable.

\begin{lemma}\label{lem:functor}
Let $\mathcal{K}$ be a small category and let $F : \mathcal{K} \to \C$ be a functor.
Consider the multispan whose right indices are the objects $k$ in $\mathcal{K}$, with object $F k$, and whose left indices are the morphisms $f : k \to k'$ in $\mathcal{K}$, with object $F k$ and the two morphisms $\id : F k \to F k$ and $F f : F k \to F k'$.
Its multicoequaliser is the colimit of $F$.
\end{lemma}

\begin{proof}
A multicofork on this multispan is the same thing as a cocone on $F$.
\end{proof}

\begin{remark}
The category that indexes this multispan is the opposite of the \emph{subdivision category} of $\mathcal{K}$ in the sense of Mac Lane \cite[\S IX.5]{maclane1998}.
The lemma is dual to the combination of Propositions~1 and~3 in op.\ cit., which express a limit as an end and an end as a limit indexed by the subdivision category.
\end{remark}

Let $M$ be a multispan in $\C$, as above.
For each subset $S \subseteq L + R$, let $M_S$ be the multispan obtained by restricting $M$ to the left indices in $S$ and to the right indices that are in $S$ or of the form $s(l)$ or $t(l)$ for some left index $l$ in $S$.
Let $B_S$ be the multicoequaliser of $M_S$.
The universal property gives a morphism $B_S \to B_T$ whenever $S \subseteq T$, and a morphism $c_S : B_S \to B$ for every multicofork $B$ on $M$.
If $\kappa$ is an infinite cardinal and $S$ is $\kappa$-small, then $M_S$ is also $\kappa$-small.

\begin{proposition}\label{prop:restrict}
Let $\kappa$ be a regular cardinal and let $B$ be the multicoequaliser of $M$.
Then $B$ is the colimit of the objects $B_S$, where $S$ varies over the $\kappa$-small subsets of $L + R$, ordered by inclusion.
This is a $\kappa$-directed colimit.
\end{proposition}

\begin{proof}
The poset of $\kappa$-small subsets is $\kappa$-directed because $\kappa$ is regular.
Let $Z$ be the vertex of a cocone on this diagram, with components $z_S : B_S \to Z$.
For each right index $r$, let $y_r : M r \to Z$ be the composite of the coprojection $M r \to B_{\{ r \}}$ and $z_{\{ r \}}$.
If $S$ is a $\kappa$-small subset and $r$ is a right index of $M_S$, then the composite of the coprojection $M r \to B_S$ and $z_S$ is also $y_r$, as can be seen by comparing both with $S \cup \{ r \}$.
Applying this to $S = \{ l \}$ for a left index $l$, we deduce that $y_{s(l)} \circ u_l = y_{t(l)} \circ v_l$.
Hence there is a unique morphism $B \to Z$ compatible with the morphisms $y_r$, and this is the unique morphism compatible with the morphisms $z_S$.
\end{proof}

\begin{lemma}\label{lem:retract}
Let $\kappa$ and $\lambda$ be regular cardinals, and suppose that $\C$ is locally $\kappa$-presentable.
If $X$ is a $\lambda$-presentable object in $\C$, then $X$ is a retract of the multicoequaliser of a $\lambda$-small multispan of $\kappa$-presentable objects.
\end{lemma}

\begin{proof}
The object $X$ is the colimit of a small diagram of $\kappa$-presentable objects, and hence the multicoequaliser of a multispan $M$ of $\kappa$-presentable objects, by Lemma~\ref{lem:functor}.
Apply Proposition~\ref{prop:restrict} to $M$ and the cardinal $\lambda$.
Since $X$ is $\lambda$-presentable, $\id_X : X \to X$ factors through $c_S : B_S \to X$ for some $\lambda$-small subset $S$, so $X$ is a retract of $B_S$.
\end{proof}

Now let $B$ be the multicoequaliser of $M$, with coprojections $b_r : M r \to B$, and let $X$ be a retract of $B$, given by morphisms $i : X \to B$ and $p : B \to X$ in $\C$ such that $p \circ i = \id_X$.
For each right index $r$, suppose given a subset $S(r) \subseteq L + R$ and a morphism $e_r : M r \to B_{S(r)}$ such that $c_{S(r)} \circ e_r = i \circ p \circ b_r$.
Let $M'$ be the multispan in $\C$ defined as follows.
\begin{itemize}
\item There are two right indices for each right index $r$ of $M$, namely $r$ itself, with object $M r$, and $r'$, with object $B_{S(r)}$.
\item Each left index $l$ of $M$ is a left index of $M'$, with the same object and the same morphisms $u_l$ and $v_l$.
\item For each right index $r$ of $M$ and each right index $q$ of $M_{S(r)}$, there is a left index with object $M q$ and the two morphisms $\id : M q \to M q$ and the coprojection $M q \to B_{S(r)}$.
\item For each right index $r$ of $M$, there is a left index with object $M r$ and the two morphisms $\id : M r \to M r$ and $e_r : M r \to B_{S(r)}$.
\end{itemize}

\begin{proposition}\label{prop:enlarge}
The multicoequaliser of $M'$ is $X$, with components $p \circ b_r : M r \to X$ and $p \circ c_{S(r)} : B_{S(r)} \to X$.
\end{proposition}

\begin{proof}
The given morphisms constitute a multicofork on $M'$.
For the last kind of left index, this is because $p \circ c_{S(r)} \circ e_r = p \circ i \circ p \circ b_r = p \circ b_r$.

Consider a multicofork on $M'$ with vertex $Y$ and components $y_r : M r \to Y$ and $y'_r : B_{S(r)} \to Y$.
By the first kind of left index, there is a unique morphism $x : B \to Y$ such that $x \circ b_r = y_r$ for every $r$.
By the second kind, $x \circ c_{S(r)}$ and $y'_r$ agree on $M q$ for every right index $q$ of $M_{S(r)}$, so $x \circ c_{S(r)} = y'_r$.
By the third kind, we have the following equations for every $r$:
\[
x \circ i \circ p \circ b_r = x \circ c_{S(r)} \circ e_r = y'_r \circ e_r = y_r = x \circ b_r
\]
Hence $x \circ i \circ p = x$, and therefore $x \circ i : X \to Y$ is a morphism of multicoforks.
If $m : X \to Y$ is any morphism of multicoforks, then $m \circ p \circ b_r = y_r$ for every $r$, so $m \circ p = x$ and $m = m \circ p \circ i = x \circ i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
(i) $\Rightarrow$ (ii).
Let $X$ be a $\lambda$-presentable object in $\C$.
By Lemma~\ref{lem:retract}, $X$ is a retract of the multicoequaliser $B$ of a $\lambda$-small multispan $M$ of $\kappa$-presentable objects.
Let $i : X \to B$ and $p : B \to X$ be as above.
For each right index $r$, the object $M r$ is $\kappa$-presentable, so by Proposition~\ref{prop:restrict} there exist a $\kappa$-small subset $S(r)$ and a morphism $e_r : M r \to B_{S(r)}$ such that $c_{S(r)} \circ e_r = i \circ p \circ b_r$.
Then $X$ is the multicoequaliser of the multispan $M'$, by Proposition~\ref{prop:enlarge}.
Each $B_{S(r)}$ is the multicoequaliser of a $\kappa$-small multispan of $\kappa$-presentable objects, so $M'$ consists of $\kappa$-presentable objects.
Since $\kappa \le \lambda$ and $\lambda$ is regular, $M'$ is $\lambda$-small.

(ii) $\Rightarrow$ (i).
Every $\kappa$-presentable object is $\lambda$-presentable, and the class of $\lambda$-presentable objects is closed under $\lambda$-small colimits.
\end{proof}

\begin{remark}
The construction uses colimits of $\kappa$-small diagrams, so it does not apply to accessible categories in general.
\end{remark}

\section{The formalisation}\label{sec:formalisation}

Theorem~\ref{thm:main} has been formalised in Lean~4, using the library Mathlib \cite{mathlib}.
The formalisation is available at \url{https://github.com/zhenlin/retract-free-presentations}, and this note refers to version 1.0.0 (commit \href{https://github.com/zhenlin/retract-free-presentations/tree/ed196449835471e575bd4fb6717b7b489ba5e9be}{\texttt{ed19644}}), which is archived at \url{https://doi.org/10.5281/zenodo.25671509}.
All the notions that appear in the statement are defined in Mathlib.
The proof depends on no axioms other than the three standard ones, namely propositional extensionality, the axiom of choice, and the soundness of quotients.
The correspondence with Section~\ref{sec:multispans} is as follows.
\begin{center}
\small
\begin{tabular}{ll}
Lemma~\ref{lem:functor} & \lean{MultispanIndex.isColimitCoforkOfCocone} \\
Proposition~\ref{prop:restrict} & \lean{MultispanIndex.isColimitRestrictCocone} \\
Lemma~\ref{lem:retract} & \lean{exists_retract_multicoequalizer} \\
Proposition~\ref{prop:enlarge} & \lean{MultispanIndex.isColimitRetractCofork} \\
Theorem~\ref{thm:main} & \lean{isCardinalPresentable_iff_exists_colimitsOfShape}
\end{tabular}
\end{center}

This note was written by Claude Opus 5.6, in response to a question about the status of the theorem.
Claude also proposed the proof, wrote the formalisation, and searched the literature, under human direction.
The resemblance to the proof of \cite[Proposition~2.3.11]{makkaiPare1989} was recognised only after the relevant pages had been supplied.
This should not be taken as evidence that the proof was found independently, since the literature may have been included in the training data.

This note and the formalisation are released under the CC0~1.0 public domain dedication.

\bibliographystyle{amsplain}
\bibliography{references}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{adamekRosicky1994}
Ji{\v{r}}{\'\i} Ad{\'a}mek and Ji{\v{r}}{\'\i} Rosick{\'y}, \emph{Locally
  presentable and accessible categories}, London Mathematical Society Lecture
  Note Series, vol. 189, Cambridge University Press, Cambridge, 1994.

\bibitem{bartonAnswer}
Reid Barton, \emph{Answer to ``$\mu$-presentable object as $\mu$-small colimit
  of $\lambda$-presentable objects''}, MathOverflow, 2019,
  \url{https://mathoverflow.net/a/325293}.

\bibitem{bartonQuestion}
\bysame, \emph{$\mu$-presentable object as $\mu$-small colimit of
  $\lambda$-presentable objects}, MathOverflow, 2019,
  \url{https://mathoverflow.net/q/325278}.

\bibitem{gabrielUlmer1971}
Peter Gabriel and Friedrich Ulmer, \emph{Lokal pr{\"a}sentierbare
  {K}ategorien}, Lecture Notes in Mathematics, vol. 221, Springer-Verlag,
  Berlin, 1971.

\bibitem{maclane1998}
Saunders Mac~Lane, \emph{Categories for the working mathematician}, second ed.,
  Graduate Texts in Mathematics, vol.~5, Springer-Verlag, New York, 1998.

\bibitem{makkaiPare1989}
Michael Makkai and Robert Par{\'e}, \emph{Accessible categories: the
  foundations of categorical model theory}, Contemporary Mathematics, vol. 104,
  American Mathematical Society, Providence, RI, 1989.

\bibitem{mrv2014}
Michael Makkai, Ji{\v{r}}{\'\i} Rosick{\'y}, and Luk{\'a}{\v{s}}
  Vok{\v{r}}{\'\i}nek, \emph{On a fat small object argument}, Adv. Math.
  \textbf{254} (2014), 49--68.

\bibitem{rosickyAnswer}
Ji{\v{r}}{\'\i} Rosick{\'y}, \emph{Answer to ``$\mu$-presentable object as
  $\mu$-small colimit of $\lambda$-presentable objects''}, MathOverflow, 2019,
  With comments by M.~Shulman. \url{https://mathoverflow.net/a/325332}.

\bibitem{shulmanComment}
Michael Shulman, \emph{Comment of 12 {M}arch 2019}, MathOverflow, 2019,
  \url{https://mathoverflow.net/a/306129}.

\bibitem{mathlib}
{The mathlib Community}, \emph{The {L}ean mathematical library}, Proceedings of
  the 9th {ACM} {SIGPLAN} {I}nternational {C}onference on {C}ertified
  {P}rograms and {P}roofs, Association for Computing Machinery, 2020,
  pp.~367--381.

\end{thebibliography}

\end{document}